\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Random OT Extension by Binary Tensor Packing},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\B}{\mathbb F_2}
\newcommand{\F}{\mathbb F}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathsf T}
\newcommand{\HH}{\mathcal H}

\title{\bfseries\fontsize{17}{20}\selectfont Random OT Extension by\\[2pt] Binary Tensor Packing}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Can we generate $N$ random oblivious transfers with exponentially small
error using $o(N\lambda/\log\lambda)$ bits of communication and
polynomial work? We give such a protocol for polynomial
$N\ge\lambda(\log_2\lambda)^4$ in the classical programmable random
oracle model with $O(\lambda)$ ideal string transfers. It tolerates
one static malicious corruption with abort. Total communication is
\[
 O\!\left(\frac{N\lambda}{(\log\lambda)^{1+\eps}}
         +\lambda^2(\log\lambda)^{5/2}\right),
 \qquad \eps=\log_7(24/23).
\]
The central construction encodes an $84$ by $8$ binary outer product
using $92$ linear labels of seven bits each. Quadratic reconstruction
survives tensor powers on arbitrary binary inputs. A polynomial
consistency test makes the selected hash inputs agree across all
accepting secrets. This gives security even for oracle queries made
after delivery, without conditioning the error bound on acceptance.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
Guy Zyskind directed the investigation of communication in oblivious
transfer extension. He selected the large-batch result for further
work and requested independent scrutiny of its security, a comparison
with prior protocols and formal verification.

OpenAI's Codex proposed the binary tensor construction and the polynomial
consistency test. Codex agents developed the simulation arguments, checked
the effect of queries after delivery and found the eight-coordinate
construction used here. They derived its explicit quadratic formulas,
formalized the algebra, finite security experiments and cost bounds in
Lean, and wrote the paper. The appendix specifies how the formal
experiments relate to the protocol.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Consider $N$ independent random oblivious transfers. Bob gets two
random strings per row. Alice gets a random bit and the corresponding
string. How much must the parties communicate to generate these
correlations from a short batch of ideal transfers and a random oracle?

In the extension of Ishai, Kilian, Nissim and Petrank~\cite{iknp},
the basic matrix has one column per hidden bit. Sending one correction
per column costs order $\lambda$ bits per row. Roy's
SoftSpokenOT~\cite{roy} gives a tradeoff of roughly $\lambda/b$ bits
with a work factor $2^{b-1}/b$. Taking $b$ of order $\log\lambda$
gives the familiar $N\lambda/\log\lambda$ scale for polynomial work.
We ask whether one can improve the logarithmic factor while keeping
both the internal security parameter and the output length linear in
$\lambda$. We compare communication for random transfers. Delivering
chosen messages involves a separate payload cost.

\begin{theorem}\label{th:main}
Let $\lambda=2^k$, $k\ge16$, and $\eps=\log_7(24/23)$. In the model
of Section~\ref{sec:model}, there is a protocol for $N$ random
transfers of $\lambda$-bit strings using at most $131\lambda$ ideal
transfers of $2\lambda$-bit strings. Its communication in bits, including
a charge for these transfers, is at most
\begin{equation}\label{eq:bound}
 32 N\lambda/k^{1+\eps}+5000\lambda^2 k^{5/2}.
\end{equation}
Work is polynomial in $N$ and $\lambda$. For polynomial $N$ and
sufficiently large $\lambda$, its distinguishing error against at most
$2^{\lambda/4}$ classical oracle queries is at most
$36\cdot 2^{-3\lambda/2}$. For $N\ge\lambda k^4$ the bound
in~\eqref{eq:bound} is $o(N\lambda/k)$.
\end{theorem}

Rounding the security parameter up to a power of two and truncating the
strings gives the same asymptotic bounds. The gain $\eps$ is about
$0.02187$. It is an asymptotic improvement. The setup cost and the
work to evaluate the tables can be substantial.

\pa{Idea}
Suppose Bob lacks just the entry indexed by a $b$-bit linear function
of his secret in each of several tables. Alice sends the parity of a
table masked by a linear function of her choices. Bob fills the hole
using this parity. The error at the hole is precisely the masking bit.
By weighting entries before summation, the parties obtain correlated
matrices. The problem is to recover as many products of choice and
secret bits as possible per table.

One direct table gives $b$ products. We obtain $84\cdot8/92>7$
products per table with seven-bit indices. The small excess can be
multiplied. We construct quadratic forms whose coefficient matrices
are symmetric with prescribed diagonals after summation. These two
conditions persist under tensor products. This avoids any assumption
that the inputs to a large instance are themselves pure tensors.

A second issue arises when Alice supplies inconsistent tables. Bob can
accept for some secrets and reject for others. We check polynomial
projections and prove that, outside a small exceptional event, the
selected hash inputs are constant on the entire accepting set. An
attempt to read an opposite branch then singles out at most one secret,
even following successful delivery.

\pa{Comparison}
The scale above is a benchmark for a particular tradeoff. In
Section~\ref{sec:cost} we also derive it by substituting direct tables
in our own protocol, keeping the security experiment fixed. The
malicious checks in the OT extension literature, including the
reexamination of KOS~\cite{kos,diamond}, motivate spelling out how
rejection and subsequent queries are handled. Our proof does not
invoke their security theorems. Key-homomorphic PRFs~\cite{scholl}, pseudorandom correlation
generators for silent OT~\cite{silent} and public-key techniques~\cite{quiet,root}
give different routes to low communication under additional assumptions. Work on compressing
small-domain linear correlations~\cite{pcf} is also relevant. Our
algebraic requirement is a binary outer product with a single
punctured position per table.

\section{The experiment}\label{sec:model}

The parties communicate over an authenticated channel in a fixed
order. Queries to a classical random oracle are private. All local
coins are independent. The base functionality takes a pair of
$\kappa=2\lambda$ bit strings from Alice and a bit from Bob, and
returns the selected string to Bob. We use one local batch. Both
parties must supply their complete inputs before any selected keys are
released. We charge $3\kappa$ bits per transfer for the two inputs
and one output string.

The ideal output consists of independent uniform pairs
$(Y_{j,0},Y_{j,1})$ for Bob and $(a_j,Y_{j,a_j})$ for Alice, with
independent uniform bits $a_j$. There is one static malicious
corruption in a stand-alone execution with abort. The simulator learns
the corrupt party's output before authorizing honest delivery. It
implements the local base service and sees the corrupt party's inputs
to it. It answers external oracle queries, programs its local
answer table and continues to answer after delivery. There is no
external global oracle. Any change to a previously observed answer
is charged to the distinguishing bound. The test may see the
honest output. We bound the difference of event probabilities in the
two experiments. A query budget $Q$ includes preprocessing by the
adversary or test and their later queries. Advice is independent of
the oracle. The simulator uses polynomial work in the public
parameters and the length of the interaction.

We use independent oracle domains for setup, commitment and outputs.
All strings and tuples have public injective encodings. Setup uses a
$\kappa$-bit answer for each tagged key. A longer stream uses successive
block tags and truncation. The commitment is $\HH_c(\alpha)$ with a
$\kappa$-bit input and output. The output oracle $\HH_o$ returns
$\lambda$ bits. Messages have fixed sizes. Early termination or
malformed messages cause abort. There is no verification feedback
until the final bit. We analyze the generation of hashed random
transfers only.

\section{Binary packing}\label{sec:gadget}

All operations in this section are over $\B$. For integers $m,n,L,w$
we seek weights $g_i\in\B^n$, maps $P_i:\B^L\to\B^w$ linear and
maps $D_i:\B^w\to\B^{n\times L}$ quadratic, $1\le i\le m$, with
\begin{equation}\label{eq:outer}
 \sum_i (g_i^\T u) D_i(P_i x)=u x^\T
 \qquad (u\in\B^n,\ x\in\B^L).
\end{equation}
Write $D_i(y)_{s\ell}=y^\T M_{i,s,\ell}y$.
It suffices that for each choice index $a$ and output indices $s,\ell$
the matrix
\begin{equation}\label{eq:mat}
 S_{a,s,\ell}=\sum_i g_{i,a}P_i^\T M_{i,s,\ell}P_i
\end{equation}
is symmetric with diagonal $\mathbf1_{a=s}e_\ell$. Indeed the
off-diagonal terms then cancel and $x_j^2=x_j$ on bits. Conversely,
evaluating the quadratic identity at the unit vectors and their
pairwise sums gives both conditions.

\begin{lemma}\label{lem:small}
There is a family satisfying~\eqref{eq:mat} with
$(m,n,L,w)=(92,84,8,7)$.
\end{lemma}
\begin{proof}
Put $J=\{1,\ldots,8\}$ and let $A$ consist of the $28$ pairs and
$56$ triples of $J$. Choices are indexed by $A$. A table is indexed
by a singleton or a member of $A$. Let $v_i$ be its incidence vector.
Choose $P_i$ with kernel $\langle v_i\rangle$ by adding the bit at a
fixed pivot in $i$ times $v_i$ to the input and dropping the pivot.
In the column of weights indexed by $a\in A$ place a one at the table
$a$ and at the singletons belonging to $a$, and zeros elsewhere.

Fix $s\in A$. We first construct quadratic functions $F_j$ independent
of $x_j$ such that
\begin{equation}\label{eq:diff}
 \sum_{j\in a}\big(F_j(x+v_a)+F_j(x)\big)=\mathbf1_{a=s}
 \qquad(a\in A).
\end{equation}
For a triple $\{p,q,r\}$ put $F_p=x_qx_r$, $F_q=x_rx_p$ and
$F_r=x_px_q$, setting all other entries to zero. In the sum of
differences every linear term occurs twice. The constant is three
copies of $\mathbf1_{\{p,q,r\}\subseteq a}$ and hence equals the
desired indicator. For a pair $\{p,q\}$ start with $F_p=x_q^2$.
Its difference sum tests containment of the pair. Add the triple
families for all triples containing the pair. This cancels precisely
the other positive cases.

For target $(s,\ell)$ use the following quadratic functions on the
original eight bits at the singleton and the other tables, respectively,
\[
 B_{\{j\}}(x)=(v_s)_\ell F_j(x),\qquad
 B_a(x)=\mathbf1_{a=s}x_\ell^2+(v_s)_\ell\sum_{j\in a}F_j(x).
\]
Each $B_i$ is unchanged by translation by $v_i$. For the second
formula this follows from~\eqref{eq:diff}, since the two changes are
$\mathbf1_{a=s}(v_a)_\ell$ and $\mathbf1_{a=s}(v_s)_\ell$.
Evaluate $B_i$ on the linear section inserting zero at the pivot to
obtain the required form on seven bits. The weighted sum for $a$ is
$\mathbf1_{a=s}x_\ell^2$. The criterion above finishes the proof.
\end{proof}

\begin{proposition}\label{prop:tensor}
For each $t\ge0$ there is an explicit family for
$(m,n,L,w)=(92^t,84^t,8^t,7^t)$.
\end{proposition}
\begin{proof}
Index every coordinate by a tuple. Take tensor products of the
corresponding weights, maps and matrices, including all target
indices in the tensor product of the matrices. Distributing the
finite sum in~\eqref{eq:mat} gives the tensor product of the small
$S$ matrices. Transposition and extraction of the diagonal commute
with this product. The criterion therefore applies to every input,
by evaluating the resulting quadratic forms on the full space.
For $t=0$ all maps are scalar with coefficient one.
\end{proof}

\section{The protocol}\label{sec:construction}

\pa{Parameters}
Set $t=\floor{\log_7 k}$ and use Proposition~\ref{prop:tensor}.
Choose
\[
\begin{aligned}
 h&=\floor{2\lambda/L}+1,& K&=hL,&
 r&=128\lambda=2^s,& s&=k+7,\\
 d&=n(\floor{16\lambda/n}+1),&
 c&=\floor{N/(ds)}+1,&
 M&=ds(c+2).
\end{aligned}
\]
Since $7^t\le k$, we have $8^t,84^t,92^t\le k^3\le\lambda$.
In particular $2\lambda\le K\le3\lambda$ and $r/8\le d\le r/4$.

Fix a binary basis of $F=\F_r$. A column is a polynomial in $F[z]$
of degree less than $d$, encoded by $ds$ bits. Alice puts independent
uniform bits $u_1,\ldots,u_N$ into $c$ data columns in a fixed order,
padding with zeros. She appends two independent uniform mask columns.
Write $U$ for the resulting vector of $c+2$ polynomials, or equivalently
the $M$ bits. We use the same packing on each column of an $M$ by $K$
binary matrix. All maps between these layouts are fixed and additive.

\pa{Base transfers}
Alice submits $K+r$ independent pairs of uniform keys. Bob uses the
$K$ bits of a uniform $X\in\B^K$ and independent bits $\zeta_i$ for
$i\in F$. The first keys give encodings of the input bits of $X$.
The other keys are for the check.

\subsection{Generating punctured tables}

Split $X$ into $h$ chunks of $L$ bits. For each chunk $x$ and each
table index $i$ Bob needs all entries except the one at $P_i x$.
Alice samples a fresh uniform root and expands a binary tree of
depth $w$. Each child is the oracle value on its parent key with a
tag specifying the tree, parent position and side. At level $l$ let
$T_{l,b}$ be the XOR of all child keys on side $b$. Bob is to receive
$T_{l,1-b}$ when bit $l$ of his label is $b$. Starting at the root,
he knows all parents except the one on his path. He can therefore
subtract the known children on side $1-b$ from the total and recover
the missing sibling. Induction recovers every off-path leaf.

We implement the linear label map by XOR gates. An internal wire has
two independent uniform keys $q_0,q_1$. For input occurrence $j$ of a
gate let $p_{j,b}$ be the oracle pad on the corresponding input key for
bit $b$. Use a distinct tag for each occurrence, including each use of
a wire, and for each bit. Alice sends
\begin{equation}\label{eq:gate}
 d_j=p_{j,0}+p_{j,1}+q_0+q_1,\qquad e=q_0+\sum_jp_{j,0}.
\end{equation}
From his keys for $b_j$, Bob gets the key for the XOR by computing
$e+\sum_j(p_{j,b_j}+b_jd_j)$. Add a final one-input gate for each
label bit whose output keys are $q_b=T_{l,1-b}$. These keys are used
only as totals. The construction has no need for a test of equality
between a candidate key and an authentic key.

\pa{Corrections}
Break the $M$ bits into blocks of $n$ bits. Each leaf supplies one
stream bit per block under fresh tags for its tree, leaf and block
index. For a block $v$ and a given chunk and table, write $z_{i,y}$
for the bit at leaf $y$. Alice sends the single bit
\[
 C_i=\sum_y z_{i,y}+g_i^\T v .
\]
Bob fills the missing entry so that the parity is $C_i$. Alice
computes $\sum_{i,y}z_{i,y}D_i(y)$ for her $n$ by $L$ submatrix,
and Bob does the same with the completed tables. The only change
per table occurs at $P_i x$. Hence~\eqref{eq:outer} gives the
following relation for the assembled matrices $V,W$,
\begin{equation}\label{eq:matrix}
 W=V+U X^\T .
\end{equation}
Here $U$ on the right is a binary column vector. After packing, the
same equation holds for each vector of polynomials $W_\ell,V_\ell$,
with $X_\ell$ acting by a bit.

\subsection{Consistency and output}\label{sec:check}

For $i\in F$, expand the two checking keys into $R_{i,b}\in F^{c+2}$,
using disjoint tags for every row, branch and stream block. Bob knows
$R_{i,\zeta_i}$. Alice's first message consists of the gate packets,
the corrections, the digest $\HH_c(\alpha)$ for independent uniform
$\alpha\in\{0,1\}^\kappa$, and
\[
 D_i'=R_{i,0}+R_{i,1}+U(i) \qquad(i\in F).
\]
Evaluation at $i$ acts componentwise. The prime distinguishes these
packets from the binary reconstruction matrices.

Bob sends $c$ independent uniform polynomials $p_j$ of degree below
$d$, a fresh uniform $\kappa$-bit $\beta$ and $N$ fresh uniform bits
$f_j$. For vectors of polynomials define
\[
 \Phi(Y)=\sum_{j=1}^c p_jY_j+Y_{c+1}+z^dY_{c+2}.
\]
Use ordinary polynomial multiplication. Let $\phi_i$ be the linear
form over $F$ with coefficients $p_j(i),1,i^d$ in this order.

Alice opens $\alpha$, $\bar U=\Phi(U)$, all $\bar V_\ell=\Phi(V_\ell)$
and the two scalars $\rho_{i,b}=\phi_i(R_{i,b})$ for each $i$.
Bob checks the digest, the degree bounds below $2d$ for projected
polynomials, and all equations
\begin{equation}\label{eq:test}
\begin{aligned}
 \rho_{i,\zeta_i}&=\phi_i(R_{i,\zeta_i}),\\
 \phi_i(D_i')&=\rho_{i,0}+\rho_{i,1}+\bar U(i),\\
 \Phi(W_\ell)&=\bar V_\ell+X_\ell\bar U .
\end{aligned}
\end{equation}
He sends a single decision bit. On acceptance Bob takes
\[
 Y_{j,b}=\HH_o(\alpha,\beta,j,b,W_j+(b+f_j)X),
 \qquad j=1,\ldots,N,\quad b\in\B,
\]
where $W_j$ here denotes the unpacked data row. Alice takes
$a_j=u_j+f_j$ and $\HH_o(\alpha,\beta,j,a_j,V_j)$.

\begin{proposition}
Honest execution gives the ideal output distribution.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:matrix} implies the last check, and linearity gives
the two stream checks. It also gives $W_j+(a_j+f_j)X=V_j$.
All $2N$ output inputs are distinct by their row and branch tags.
This domain is independent of the setup and of the choices, which
are uniform even for fixed flips.
\end{proof}

\section{Security}\label{sec:security}

We prove bounds for arbitrary finite adaptive tests with the prescribed
query limit. Preprocessing and queries between messages are allowed.
A deterministic test on a fixed choice of its coins is a finite tree.
At each node it either makes a query, chooses its next message or
finishes. One can fix oracle domains that are not being changed and
then average over them. A query tree for the remaining domain just
runs through all intervening steps internally. This representation
also permits stopping early. On malformed transcripts take a fixed
dummy continuation and ignore its output except for the simulated
abort. An aborted party retains access to its oracle.

\subsection{Three changes of experiment}\label{sec:changes}

Let $P\ge1$ bound all honest setup oracle calls, counting both visible
and hidden calls. We use complete independent random tables for the
proof. The simulators sample entries as needed.

\pa{Fresh nonce}
Let a prefix make at most $Q$ queries, each of which can read a whole
row of a random table. Let $h$ be a uniform $\kappa$-bit row index
independent of the prefix. Replacing row $h$ just after the prefix by
an independent row changes the probability of an event by at most
$Q2^{-\kappa}$. Couple the two prefixes using the table before and
after replacement. If the original log misses $h$, all answers agree
by induction. We use this argument on each side of a comparison,
once with $\alpha$ as row and once in the other corruption case with
$\beta$ as row. Inside a fresh row, specifying independent uniform
outputs at distinct points has exactly the law of reading those
points from a natural oracle. This follows by counting completions
of the remaining entries.

\pa{Commitment}
For honest Alice, replace the digest by an independent uniform string
and set $\HH_c(\alpha)$ to this value just before opening. Resampling
one cell as above costs at most $Q2^{-\kappa}$. For dishonest Alice,
record the commitment queries before Bob's challenge. Use a fixed
preimage in this log if there is one, and require any successful
opening to equal it. The cost is at most $(Q+1)^2 2^{-\kappa}$.
Indeed, on the first read of each new cell before the challenge,
a collision with an earlier answer has conditional probability at
most $Q2^{-\kappa}$. On each new read afterwards, the committed digest
is fixed and the probability of hitting it is $2^{-\kappa}$. Include
one final read of the supplied opening even if unqueried. In the
absence of these events the additional requirement changes nothing.

\pa{Hidden keys}
For corrupt Bob, replace the following oracle answers by independent
tapes without changing the public oracle. Use the pads on unselected
wire keys, the two children of each active path node, the missing leaf
streams and the unselected check streams. The replacement includes
the sibling at each level. Its value can be exposed. The missing
parent key must stay hidden.

\begin{lemma}\label{lem:erase}
The tapes and the simulated gate packets below change the probability
of any event by at most $P(P+Q)2^{-\kappa}$.
\end{lemma}
\begin{proof}
Fix the base selections and selected keys for the moment. For each
occurrence in~\eqref{eq:gate} the unselected pad is used just once.
Conditional on all wire keys and tree totals, the change from the
unselected pads to the $d_j$ is a translation. We can therefore
sample the $d_j$ independently and set $e$ by solving the selected
output equation. Only the selected output and known pads are needed.
At terminal gates the selected output is the opposite total, entirely
determined by the sibling subtrees. The argument permits dependent
terminal totals. In particular, it removes every use of an active
path key in computing the simulated packets.

The hidden calls have distinct tags and form a forest. The keys at
the roots are unselected independent keys or tree roots. Each
nonroot address uses a key produced earlier in the forest. On
independent tapes the active path keys remain uniform even given
the siblings, missing stream bits, simulated gate packets and all
public oracle answers. The same holds for unselected wire and
checking keys. A public or visible query at a given tag can hit the
hidden key there with probability at most $2^{-\kappa}$. There are
at most $P$ hidden tags and at most $P+Q$ queries to consider.
This argument allows later disclosure of the missing bits.

For clarity, the comparison can be made by filling the hidden cells
of an independent oracle in forest order. For a fixed selection, the
keys and hidden answers have the real joint law because each tag is
new. On a run whose public log misses these addresses every public
answer is unchanged. If Bob chooses his selections after oracle
preprocessing, partition by the prefix result. In each part use
the forest for that result and include the prefix in the log. On a
miss, the filled table gives the same prefix and hence the same
selection. The mass of such runs contributing to an event is bounded
by its real mass, by summing the disjoint prefix cases. Apply the same
argument to the complement. The hit bound is computed on the original
independent table with its observed prefix, so there is no factor
for the number of possible selections.
\end{proof}

\subsection{A corrupt sender}\label{sec:bob}

The simulator records Bob's $X,\zeta$ at the local transfers. It
supplies uniform selected keys, constructs the sibling subtrees and
simulates the gate packets by Lemma~\ref{lem:erase}. It sends uniform
independent corrections and checking packets and an independent
digest. It can compute Bob's completed $W$ and the known checking
streams. On a valid challenge it draws a uniform polynomial $Z$ of
degree below $2d$. It answers with
\[
 \bar U=Z,\qquad \bar V_\ell=\Phi(W_\ell)+X_\ell Z.
\]
For each $i$ it supplies the true known opening and sets the other
one to $Z(i)+\phi_i(D_i')+\rho_{i,\zeta_i}$. It assigns the digest at
$\alpha$ and programs both output addresses of each row to Bob's
ideal pair before disclosing $\alpha$. It honors Bob's decision on
delivery. In this and the next simulation, a programmed cell
replaces its previous contents. The estimates include the possibility
of earlier queries to the cell.

To prove the simulation, first apply Lemma~\ref{lem:erase} and delay
the commitment assignment. For any fixed $U$, the missing bit in
each block and table is a one-time pad on its correction. The
unselected checking stream at each $i$ similarly masks $D_i'$.
Translation to these packets as the independent variables is a
bijection. The completed matrix $W$ and Bob's known streams now
depend only on his view. In particular, changing the missing bits
and choices together to preserve the corrections does not change $W$.

Freeze the output oracle as well. Bob's queries, challenge, nonce
and flips through the end of his challenge are functions of his
earlier view and the packets. Given these, the two mask columns
contribute $U_{c+1}+z^dU_{c+2}$ to $\Phi(U)$. This is uniform over
all $2d$ coefficients, independently of the data. Every other opening
is forced by~\eqref{eq:test}. Translating the uniform data by the
fixed flips leaves the delivered choices uniform and independent.
These substitutions hold at each fixed output table before any
change to it.

In the delayed experiment $\alpha$ is independent of every observation
through the challenge. Refresh its entire output row, including all
possible values of $\beta$. Within that row the cell indexed by Bob's
chosen $\beta$ can now be programmed at the distinct branch points.
Reverse the refresh for the simulated experiment. This order allows
$\beta$ to depend on the packets and intervening queries. The final
observation may even be given the full resulting output table. The
total error is at most
\begin{equation}\label{eq:bob}
 \big(P(P+Q)+3Q\big)2^{-\kappa}.
\end{equation}

\subsection{A corrupt receiver}\label{sec:alice}

The simulator knows both submitted keys in each base transfer, so it
can compute both true check streams. Put
\[
 Z_i=D_i'+R_{i,0}+R_{i,1}.
\]
Decode the first $c$ components as evaluations of a vector $U^*$ of
degree-below-$d$ polynomials, allowing at most $e=r/4$ erroneous
rows in total. Use zero on failure. Only the first $N$ designated
bits $u_j^*$ will be used. There is no restriction on how the
malicious gate packets induce the matrix $W(x)$ for a hypothetical
secret $x$.

\pa{Decoding}
There is at most one such vector because two different vectors
agree at fewer than $d$ points. Solve for $E\ne0$ of degree at most
$e$ and polynomials $A_j$ of degree below $d+e$ satisfying
$A_j(i)=E(i)Z_{ij}$ for all $i,j$ in the data columns. These are
linear equations. Test a basis of the solution space for a nonzero
locator. If a nearby word exists, the product of the factors $z-i$
over its error rows is a locator. Every solution then has
$A_j=EU_j^*$ by agreement on at least $r-e\ge d+e$ points.
Divide and recheck the distance, returning the default if necessary.

\pa{Simulation}
Extract the commitment as in Section~\ref{sec:changes}. If there is
no preimage in the log use a fixed placeholder for programming.
For the ideal choices $a$ set $f_j=a_j+u_j^*$. Sample the remaining
challenge and Bob's private $X,\zeta$ honestly. Before sending the
challenge, program the points with nonces $\alpha,\beta$, row $j$,
branch $a_j$ and raw input
\begin{equation}\label{eq:selected}
 T_j(X)=W_j(X)+u_j^*X
\end{equation}
to Alice's prescribed selected outputs. Verify the received opening
against the digest and apply~\eqref{eq:test}. Authorize delivery
exactly on success. Only one $W(X)$ is computed.

Except for the commitment error bounded above, on acceptance the
received nonce equals the extracted one. Thus we can compute the
honest output using the extracted nonce throughout. On rejection no
output is delivered. Refresh the $\beta$ row in both experiments. This costs at most
$2Q2^{-\kappa}$ since the extracted $\alpha$ is fixed before the
challenge. In the refreshed cell the programmed selected values
are uniform and private until used. We may equivalently sample a
natural table, use uniform flips and take the ideal selected values
by reading the selected points. The distinct points are fixed given
the setup, secret and flips before sampling that cell. The independent
opposite values are left unassigned. Now the predecision interaction
can be fixed independently of $X,\zeta$. In particular the first
message and ordinary oracle determine the entire function $W(x)$
before $p$ is sampled. No enumeration of this function is required.

\begin{lemma}\label{lem:common}
Except with probability at most
\begin{equation}\label{eq:bad}
 \delta=2^{-r/8}+2^{2K}\big(r^{-d}+2^r r^{-r/8}\big),
\end{equation}
each $T_j(x)$ is constant over all secrets $x$ accepted by the same
transcript and checking selections.
\end{lemma}
\begin{proof}
Fix the setup, external coins, natural oracle and flips as above.
For any challenge, if either claimed opening is false at more than
$r/8$ rows, the probability of passing the known-opening checks is
at most $2^{-r/8}$ over independent $\zeta$. This test is common to
every $x$.

Consider distinct $x,x'$ and let $\ell$ be their first differing
coordinate. Put $Y=W_\ell(x)+W_\ell(x')$ in packed form. If both
are accepted, subtraction of~\eqref{eq:test} gives
\[
 \Phi(Y)=\bar U,\qquad
 \Phi\big(W_b(x)+W_b(x')+(x_b+x_b')Y\big)=0
 \quad\text{for every coordinate }b .
\]
If any vector inside the second projection is nonzero, choose the
first such coordinate before the challenge. A nonzero data component
determines at most one multiplier polynomial when all others are fixed,
since multiplication by a nonzero polynomial is injective. A nonzero
mask-only vector cannot project to zero because the coefficient ranges
are disjoint. The probability for this pair is at most $r^{-d}$.

Otherwise suppose the data evaluations of $Y$ disagree with those
in $Z_i$ on more than $r/4$ rows. Outside the first exception, at
least $r/8$ of these rows have both truthful openings. On each such
row, $\phi_i(Y(i)+Z_i)=0$. For any fixed subset of $r/8$ disagreeing
rows these constraints have probability $r^{-r/8}$. Indeed, evaluations
of each random multiplier are independent and uniform on the subset
by interpolation, since $r/8\le d$. Each equation uses a nonzero
data coefficient. Taking all subsets costs at most $2^r$.

A union bound over fewer than $2^{2K}$ ordered distinct pairs gives
\eqref{eq:bad}. Outside the exceptions the data of $Y$ decode to
$U^*$, and the unprojected differences in every coordinate equal
$(x_b+x_b')Y$. Unpacking yields $T_j(x)=T_j(x')$ for every row.
The assertion is automatic on empty and singleton accepting sets.
\end{proof}

\pa{Queries after the decision}
First give the test independent opposite values on success, leaving
their oracle cells unchanged. Fix these values and the coins above,
including $p,\zeta$. Outside the exception, on the accepting set all
selected inputs and delivered values are common. The test therefore
has the same query list for every accepting secret, including its
queries after delivery. A query for an opposite point in row $j$
must have raw input $T_j(x)+x$, so it accounts for at most one such
secret. The probability of both acceptance and an opposite hit is at
most $Q2^{-K}+\delta$.

For a fixed secret, overwrite the opposite points with the independent
values. If an accepting run misses the points, its answers, decision
and observation are unchanged. The overwritten oracle is uniform, by
distinctness of the points, which are fixed before the cell is sampled.
This couples successful observations up to the stated loss. On rejected
runs no strings are delivered and the two natural experiments coincide.
Equivalently one can compare just their accepting contributions to
an event, and use the complementary accepting event for the reverse
inequality. This uses the unconditional hit probability throughout.
Including the extraction error and fresh row, the error is at most
\begin{equation}\label{eq:alice}
 ((Q+1)^2+2Q)2^{-\kappa}+Q2^{-K}+\delta .
\end{equation}

\section{Communication and work}\label{sec:cost}

The stacked label map has a circuit obtained by applying one tensor
factor at a time. At depth zero it is the identity. To increase depth,
run eight copies of the preceding circuit and apply the $644$ by $8$
map to the resulting groups. Each output uses at most eight inputs,
so~\eqref{eq:gate} costs at most nine blocks for it. If $B_t$ counts
blocks before the terminal gates, we can reserve
\[
 B_0=0,\qquad B_{t+1}=8B_t+9\cdot644^{t+1}.
\]
Induction gives $B_t+2\cdot644^t\le32\cdot644^t$. Thus setup needs
at most $32\kappa hmw$ bits.

There are $M/n$ blocks and $hm$ corrections per block. The remaining
traffic, in transmission order, is bounded by
\[
\begin{aligned}
 &3\kappa(K+r)+rs(c+2)+\kappa\\
 &\quad{}+dsc+\kappa+N\\
 &\quad{}+\kappa+2ds(1+K)+2rs+1 .
\end{aligned}
\]
The three lines charge the base transfers, check packets and digest,
then the challenge, then openings and decision. We have
$M\le N+192\lambda k$, $r/d\le 8$ and $s\le2k$. Substitution bounds
these lines by $10N+4000\lambda^2 k$ in total. For the two main terms
use
\[
 \frac{hm}{n}\le 3\lambda\left(\frac{23}{168}\right)^t
 \le \frac{3\lambda(168/23)}{k^{1+\eps}},
 \qquad
 hmw\le3\lambda(644/8)^t\le3\lambda k^{5/2}.
\]
Here $7^{1+\eps}=168/23$ and $(644/8)^2\le7^5$. These inequalities
give~\eqref{eq:bound}. Dividing by $N\lambda/k$ gives at most
$32k^{-\eps}+5000k^{-1/2}$ when $N\ge\lambda k^4$.

All dimensions are polynomial, including $2^w\le\lambda$. Enumerating
every table, evaluating the quadratic forms directly and solving the
locator system therefore take polynomial work. One may construct $F$
by enumerating binary polynomials of degree $s$ and testing divisors
of degree at most $s/2$. This is polynomial in $r$. In particular
$P\le 2^{\lambda/4}$ eventually for each polynomial batch size. With
$Q\le 2^{\lambda/4}$, $K\ge2\lambda$, $r/8=16\lambda$, $d\ge r/8$
and $K\le3\lambda$, both~\eqref{eq:bob} and~\eqref{eq:alice} are below
$36\cdot2^{-3\lambda/2}$. This proves Theorem~\ref{th:main}.

\pa{A comparison in the same experiment}
Use a single table with $m=n=1$, $w=L=k$, the identity label and
$D(y)=y^\T$. Keep the same batching rule and checks, with these
dimensions. Its label circuit needs only terminal gates. Corrections
cost $\Theta(N\lambda/k)$ in the large-batch range and all other terms
are $O(N+\lambda^2k)$. This comparison isolates the gain from packing.
Shortening the hidden secret to a sublinear length would change
the query guarantee. For example, if $K=o(\lambda)$, an honest-acting
corrupt receiver can query both lists of all $2^K$ raw inputs for one
row once the nonces are known. The real opposite string is on its
list. In the ideal experiment the simulator has no access to that
independent string, so a list fixed before delivery contains it with
probability at most $2^{K-\lambda}$.

\section{Conclusion and Open Questions}

Binary quadratic reconstruction gives more products per table than
the label length. With the consistency test this yields a smaller
asymptotic communication bound for large batches of random transfers.
How large can $nL/m$ be for width $w$ under~\eqref{eq:mat}? Can one
reduce the setup cost enough to make the gain visible at moderate
batch sizes? Can the same improvement hold with a simulator that
cannot program the output oracle?

\clearpage
\appendix
\section{Formal verification}\label{app:lean}
\raggedright

The accompanying Lean development imports Mathlib. Names below omit
the prefix \texttt{RandomOT}. It uses finite averages, binary vector
spaces, polynomial degree spaces, interpolation, finite fields and
real limits. Its oracle is a uniform finite table and its adaptive
observations are finite query trees.

\pa{Construction}
\texttt{Base.gadget\_valid} and \texttt{Base.tensor\_packing}
prove the coefficient criterion and the outer product for arbitrary
tensor depth. \texttt{Base.run\_labels} and \texttt{Base.setup\_bound}
give the label map and block count. \texttt{Batch.correlation},
\texttt{Layout.bit\_encode} and \texttt{Layout.packet\_count} handle the
binary packing. \texttt{Gate.correct}, \texttt{Tree.recover\_all},
\texttt{Tags.opposite} and \texttt{Tags.missing} cover the gate identity,
punctured recovery and tree tags. \texttt{Layout.stream\_ports} places both streams
on nongate terminal cells. \texttt{Layout.always\_accepts} and
\texttt{Layout.random\_OT} give honest acceptance and the joint output
law from complete leaf and checking tapes.

\pa{Simulation}
\texttt{Gate.Stage.prefixed\_security} requires distinct tagged addresses,
a ranked forest, gate occurrences at separate leaves and a bounded
combined query log. \texttt{Commit.hide\_nonce} and
\texttt{Commit.extract\_change} handle the honest and dishonest
commitment cases. \texttt{Check.SenderSession.security} allows a nonce
chosen after adaptive queries on seeing the packets.
\texttt{Check.Setup.verify\_bound}, \texttt{Check.Setup.common} and
\texttt{Check.Receiver.full\_security} prove the projection, accepting-set
and adaptive output bounds for arbitrary prechallenge $W$ over a
finite field of characteristic two. The hypotheses include
$m_0\le d$, $2m_0\le e$, $d+2e\le r$ with $m_0=r/8$, $e=r/4$, and
query bounds for every continuation. \texttt{Check.locator\_recovers}
proves the decoding implication for a nonzero locator.

\pa{End-to-end statements}
For $k\ge16$, $1\le P\le2^{\lambda/4}$ and $Q\le2^{\lambda/4}$,
\texttt{Analysis.Bob.security} and
\texttt{Analysis.ReceiverSession.security} bound the difference
between actual and simulated event probabilities and prove the
traffic estimate. Each takes one adaptive strategy. The development
compiles its queries to the respective oracle domains and proves
agreement of the intermediate experiments. For Bob it takes a tagged
setup plan, disjoint stream coordinates, at most $P$ hidden calls
and the stated log bounds. For Alice it allows arbitrary setup
functions and bounds queries to the commitment, output rows and
chosen cell. Both use local oracle programming, including on the
exceptional earlier hits. \texttt{Cost.improvement} proves the
limiting ratio under the eventual batch-size hypothesis.

\pa{Instantiation}
In the sender experiment take one forest root for each tree and
one for each unselected wire or checking key. Repeated uses of a
wire point to the same root. The visible computation expands the
sibling subtrees, computes the selected pads and forms the selected
totals. The hidden computation supplies the other output keys. The
stream embedding is \texttt{Layout.streamIndex} and the conversion to
bits and field elements is \texttt{Layout.decodeStreams}. The initial
strategy records the base selections. Its next tree returns the
challenge and the final tree evaluates the test. In the receiver
experiment the setup computation can be fixed along with its oracle
and the private coins. Its two streams and completed matrix then
supply the three fields of \texttt{Check.Setup}.

The model uses typed messages and a local transfer service. The
identification of these interfaces with the gate circuit and machine
executions, the polynomial work bound and the comparisons with other
protocols are arguments in the text. The code implementing a base
service or a network protocol is outside the formal model.
\end{document}